\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\T}{^{\mathsf T}}
\title{One covariance matrix, twelve six-factor explanations\\
\large Exact nonidentifiability at the Ledermann bound}
\author{John Tripodo}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We exhibit an explicit positive-definite covariance matrix of order ten that has exactly twelve admissible six-factor decompositions, counted modulo orthogonal changes of latent coordinates. The twelve rank-six positive semidefinite Gram completions exhaust the complex projectivized diagonal-completion fibre and are regular. Thus the generic complex fibre has twelve distinct points, and an open set of real positive-definite covariances has all twelve completions real and admissible with strictly positive uniqueness variances. Even imposing one common triangular loading pattern with every permitted entry nonzero leaves twelve sign-equivalence classes, or 768 signed loading matrices. The finite certificate separates a linear rank computation from a quadratic Segre test and is reproducible using exact arithmetic. Named Lean declarations check the fixed fibre, complex and real counting, and full-support physical loading statements; the repaired standalone package passed a protected Comparator run on five advertised endpoints. The numerical nonuniqueness of order-ten six-factor analysis was reported by Bekker and ten Berge (1997); our focus is exact global exhaustion and simultaneous attainable positivity.
\end{abstract}

\section{What can the covariance determine?}
Two six-factor explanations of the same measured covariance can assign a third variable shared variances differing by a factor of about $5.28$. Both fit the identical covariance exactly. In the explicit ten-variable example below, choosing the total variance just above the largest shared variance makes the two corresponding uniqueness fractions approximately $81.05\%$ and $0.0000213\%$, respectively. These are different Gram matrices, not different rotations of the same loading matrix. Our question is how many mathematically admissible explanations can coexist, and whether the ambiguity persists under perturbation.

Assume six uncorrelated unit-variance latent factors, with pairwise uncorrelated uniqueness errors, uncorrelated with the factors. A real covariance $\Sigma$ on ten observed variables is written
\[
\Sigma=LL\T+\diag(\psi),\qquad
L\in\R^{10\times6},\quad\psi_i>0 .
\]
Orthogonal transformations $L\mapsto LU$ with $UU\T=I$ preserve this model. We count the common Gram matrix $LL\T$, or equivalently the uniqueness vector $\psi$, not arbitrary choices of factor basis. With $45$ off-diagonal observations, the rank-six symmetric matrix manifold has dimension $10\cdot6-6\cdot5/2=45$. The equality of dimensions makes a finite generic fibre possible, but does not prove dominance, regularity, or determine its cardinality, reality or positivity.

The critical equality is the Ledermann bound \cite{ledermann}. Classical work establishes generic uniqueness strictly below it \cite{bekker}; local regularity criteria go back at least to \cite{shapiro}. At equality Wilson and Worcester exhibited the six-variable three-factor ambiguity \cite{wilson}; Shapiro showed its persistence by local continuation \cite[Section 4]{shapiro}. Bekker and ten Berge reported numerical nonuniqueness for ten variables and six factors \cite[Section 3]{bekker}. We do not assert priority for the value twelve without a complete priority survey. The exact certificate and simultaneous attainment of all twelve distinct regular solutions in a full-dimensional real covariance neighborhood are our central contributions. Drton, Sturmfels and Sullivant study polynomial invariants of factor analysis by eliminating the unknown diagonals \cite{dss}. Recent work on typical ranks distinguishes minimum achievable ranks over the complex and real fields \cite{bbl}. Here the focus is instead the size and positive attainment of the completion fibre at fixed rank. A second question is whether the conventional triangular loading restrictions remove the ambiguity; they do not, even when all allowed entries are nonzero.

For $K=\R$ or $\C$, write $Y$ for the symmetric zero-diagonal off-diagonal datum and set
\[
F_K(Y)=\{d\in K^{10}:\rank(Y+\diag d)\le6\}.
\]
Over the reals the admissible subset for $\Sigma=Y+\diag v$ requires $Y+\diag d\succeq0$ and $d_i<v_i$ for every $i$.
\begin{theorem}[Exact twelve-completion chamber]\label{thm:main}
There is an explicitly specified rational datum $Y_0$ with the following properties.
\begin{enumerate}
\item Its complex fibre comprises precisely twelve distinct rank-six real positive semidefinite matrices, each regular. The compactification in $(\mathbb P^1)^{10}$ has no additional point, including at infinity.
\item On a nonempty Zariski-open subset of complex off-diagonal data the affine fibre contains exactly twelve distinct matrices of rank six.
\item There is an ordinary open neighborhood of $\Sigma_0=Y_0+13598513 I$ in the space of real symmetric matrices, consisting of positive-definite covariances with exactly twelve strictly admissible Gram decompositions. Their loadings have rank six and are unique within each Gram class modulo $O(6)$.
\item On a possibly smaller open neighborhood containing the same centre, the structural constraints $L_{ij}=0$ for $i<j$ (using the first six rows as anchors), and $L_{ij}\ne0$ for $i\ge j$, permit exactly $768=12\cdot2^6$ loading matrices with positive uniqueness variances. Choosing positive anchor diagonals gives exactly twelve.
\end{enumerate}
\end{theorem}
All real neighborhoods in this theorem allow independent variation of every covariance coordinate. The rank count on the complex open set is a count of distinct points; a separately formalized global scheme-length theorem is not used.

\section{A small description of the exact example}
Let $C(a)$ denote the $5\times5$ circulant with first row $a$ and indices modulo 5, so $C(a)_{ij}=a_{j-i}$. Set
\[
Y_0=\begin{pmatrix} C(a)&C(b)\\ C(b)&C(c)\end{pmatrix},
\]
where
\begin{align*}
a&=(0,1853229,2334573,2334573,1853229),\\
b&=(1151269,-232595,88301,88301,-232595),\\
c&=(0,2334573,2495021,2495021,2334573).
\end{align*}
The twelve diagonal vectors are two five-element cyclic orbits and two fixed vectors. In the following table, a pair of five-vectors is concatenated, and both components in each orbit are cyclically shifted together by every rotation.
\[
\begin{array}{ccl}
\toprule
\text{type}&\text{first five}&\text{last five}\\
\midrule
A&(a_1,a_2,a_3,a_3,a_2)&(a_4,a_5,a_6,a_6,a_5)\\
B&(b_1,b_2,b_3,b_3,b_2)&(b_4,b_5,b_6,b_6,b_5)\\
C&(5724037)^{[5]}&(2835973)^{[5]}\\
D&(3357429)^{[5]}&(10874527/3)^{[5]}\\
\bottomrule
\end{array}
\]
The notation $x^{[5]}$ denotes five repetitions. The exact entries are
\[
\begin{array}{r@{\ }l r@{\ }l}
a_1=&255848651769/70229 &b_1=&287751817215275500785/55397053512893\\
a_2=&3778605&b_2=&134830318461249/29210861\\
a_3=&43809249/17&b_3=&55906534719933/4111225\\
a_4=&46893905559755/13535263&b_4=&30116421539101/10236793\\
a_5=&1879134584/573&b_5=&3486500155255/1165611\\
a_6=&79502803/15&b_6=&1487212276307/588183 .
\end{array}
\]
For example, fixing all observed variances to $13598513$ yields $\Sigma_0$. The row sums of absolute off-diagonal entries are less than this value, but positive definiteness also follows directly from any of the exhibited PSD completions and positive uniqueness. The smallest gap between the cutoff $13598512$ and any completion diagonal is $7777267/4111225>0$. The rotations are symmetries of this example only; the open chamber is not restricted to circulant data. Uniformly rescaling $\Sigma_0$ by $1/13598513$ gives a correlation matrix with the identical decomposition count: scale loadings and uniqueness variances correspondingly.

For the third observed variable, the two shared variances have ratio $b_3/a_3\approx5.276846$. The chosen observed variance $13598513$ is just above the largest shared variance. The two fits have communalities as fractions of its observed variance equal to $(43809249/17)/13598513\approx0.189507$ and $(55906534719933/4111225)/13598513\approx0.999999787$. The uniqueness fractions are about $81.05\%$ and $0.0000213\%$, respectively, despite identical observed covariance. This is ambiguity in invariant communalities, not a choice of rotation. In the centered Gaussian model even arbitrarily many independent observations cannot distinguish these parameter points, because their observed laws coincide. No claim is made about non-Gaussian higher-moment models or the prevalence of such ambiguity in empirical covariances.

\section{Finite exhaustion certificate}
Set $P(s,t)=Y_0\diag(s)+\diag(t)$, where each $(s_i:t_i)$ is a projective coordinate pair. The rank-at-most-six condition is the vanishing of every seven-minor. Introduce Segre coordinates indexed by $U\subseteq\{1,\ldots,10\}$:
\[
X_U=\prod_{i\in U}t_i\prod_{i\notin U}s_i .
\]
A seven-minor of $P$, multiplied by any choice of $s_i$ or $t_i$ in its three exterior column slots, is multiaffine and linear in the $1024$ coordinates $X_U$. Call the matrix of these linear forms $A$. Its rows are generated without symbolic polynomial elimination: for row and column index sets $R,C$, the coefficient of the term choosing $t_i$ exactly at $D\subseteq R\cap C$ is
\[
(-1)^{\sum_{i\in D}(\operatorname{pos}_R(i)+\operatorname{pos}_C(i))}
\det Y_0[R\setminus D,C\setminus D].
\]
This is the ordinary expansion along the selected diagonal entries; the remaining terms in the corresponding column factors contribute $s_i$.

For each of the twelve diagonals $d^{(r)}$ define $Z_{Ur}=\prod_{i\in U}d_i^{(r)}$. The following finite checks use exact determinants, rational arithmetic, and modular Gaussian elimination, not floating-point root finding.
\begin{center}
\begin{tabular}{lr}
\toprule
certificate component&rank over $\mathbb F_{103}$\\
\midrule
twelve seed columns $Z$&12\\
actual multiaffine minor rows $A$&1012\\
Segre relations restricted to mixed seed pairs&66\\
\bottomrule
\end{tabular}
\end{center}
All seed denominators are invertible modulo 103. These modular lower bounds transfer to the rationals and to $\C$: any nonzero modular minor is the reduction of a nonzero rational minor. The supplied independent exact verifier reads the literal example and streams the minor rows by the displayed formula, checking that they annihilate $Z$. It also verifies each seed by a positive-definite principal six-pivot, a zero Schur complement, and a nonsingular normal determinant. Therefore $A$ has rank at most $1024-12=1012$, and its complex kernel is exactly the span of $Z$.

It remains to exclude mixed vectors in that span. Any projective solution has $X\ne0$ and $X=\sum_r c_r Z_r$. For $i\notin U\cup V$ the Segre relation $X_U X_{V\cup\{i\}}-X_{U\cup\{i\}}X_V=0$ becomes a linear relation on the products $c_rc_s$, $r<s$, since diagonal square terms cancel. Its coefficient for such a pair equals
\[
(d_i^{(s)}-d_i^{(r)})(Z_{Ur}Z_{Vs}-Z_{Us}Z_{Vr}).
\]
There are $\binom{12}{2}=66$ pair products. The third certificate rank forces every product to vanish, and $X\ne0$ forces exactly one coefficient to be nonzero. Consequently $X$ is proportional to a seed, $X_\varnothing\ne0$, and every $s_i$ is nonzero. Reading $X_{\{i\}}/X_\varnothing$ recovers the indicated $d_i$. This proves the fixed-fibre assertion including the exclusion at infinity.

\section{From a certificate to an open statistical chamber}
A rank-six symmetric matrix has an invertible principal six-pivot. In its block representation
\[
M=\begin{pmatrix}A&B\\B\T&D\end{pmatrix}
\]
the rank condition in that chart is $D-B\T A^{-1}B=0$. The dimension of the rank-six chart is $21+24=45$. Writing $W=A^{-1}B$, the derivative of the ten Schur equations in the ten diagonal coordinates $(u,v)$ is
\begin{equation}\label{eq:jac}
(u,v)\longmapsto\diag(v)+W\T\diag(u)W .
\end{equation}
Its kernel is the diagonal tangent subspace to the rank-six variety, so it is intrinsic, independent of the valid pivot. Direct exact rational calculation certifies invertibility at all twelve seeds (the same calculation checks positive definiteness of their pivots). The implicit function theorem gives one unique local branch near each seed.

For completeness, the projective incidence is closed in the product of complex observation space with $(\mathbb P^1)^{10}$. Its bad subset consists of points at the projective coordinate boundary and those for which no six-pivot and its corresponding normal derivative are simultaneously nonsingular. This set is closed: in the affine chart take products of the pivot determinants and the numerator normal determinants, homogenize in each slot, and include the entire boundary. Lower-rank matrices are included. Projecting the bad subset to observation space gives a Zariski-closed set by projectivity. The fixed certificate and regularity check show that it misses $Y_0$, so choose a polynomial $p$ vanishing on it with $p(Y_0)\ne0$.

On $p\ne0$ all solutions are finite and regular, and fibres are compact in the projective hull and discrete, hence finite. The implicit function theorem and compactness make their cardinality locally constant: any additional solution appearing arbitrarily close to a datum has a convergent projective subsequence and would contradict its locally unique branch. The complex complement of a polynomial hypersurface is path connected, since the line through two of its points meets the hypersurface at only finitely many points, which may be avoided by a path in that line. The cardinality is therefore twelve on this nonempty open set.

Near $Y_0$ the real implicit branches are real by conjugation and uniqueness. Each carries a positive-definite pivot and a zero Schur complement, so block congruence gives a PSD completion of rank six. Strict diagonal inequalities persist in a real neighborhood, and every complex root lies on one of the twelve branches. Letting the observed diagonal vary independently above $13598512$ gives the claimed open positive-definite chamber. If two full-rank loadings have the same Gram matrix, their column spaces coincide, hence $M=LU$ for a unique invertible $U$; applying a left inverse to their Gram equality gives $UU\T=I$. This is the classical orthogonal equivalence of equal Gram factors; see \cite[Lemma 3]{drtonxiao}.

\section{Even triangular loadings are ambiguous}
Fix the same first six variables for every completion. At the literal datum, all 72 leading principal minors of the first-six blocks are positive. For each completed Gram matrix $M$, factor its first-six block as $A=TT\T$ with $T$ lower triangular and positive diagonal. Set
\[
L=\begin{pmatrix}T\\ B\T T^{-\mathsf T}\end{pmatrix}.
\]
Block multiplication and the Schur identity give $LL\T=M$. Every entry permitted by the triangular pattern is nonzero. One may verify this without computing square roots: use a rational $LDL\T$ factorization with unit lower triangular factor and scale columns by positive square roots of the diagonal; the square roots cannot create or remove zeros. The exact checker verifies each of the 540 permitted entries across the twelve sheets.

There is also a purely determinantal formulation. In $M=LL\T$, take the first $j$ anchor columns and first $j-1$ anchor rows, replacing the last row by row $i\ge j$. In the row order $(1,\ldots,j-1,i)$ and column order $(1,\ldots,j)$ its determinant is $L_{ij}L_{jj}\prod_{k<j}L_{kk}^2$, by multiplication of the corresponding truncated triangular factors. Thus nonvanishing of every permitted loading entry is a finite list of strict polynomial inequalities in $M$. It holds at every seed, and persists in a smaller open chamber. For a given $M$, positive anchor diagonals determine a unique Cholesky factor $T$, and the remaining rows are forced by $B$. Independent column sign flips yield $2^6$ distinct anchored loadings, and there are no others. The resulting count is precisely $12\cdot64=768$.

The full-ZUTA pattern of Definition 3.6 of \cite{sturma}, with the first six rows assigned as distinct anchors, has 45 permitted real loading coordinates and ten residual variances, giving 55 parameters for 55 observed covariance entries. In the generic sign-identifiability framework of Sturma et al. \cite[Definitions 2.2 and 3.6, Example 3.8; Supplement Lemma A.4]{sturma}, the continuous covariance map has a nonempty open preimage of our open chamber, and all points in that preimage have multiple inequivalent sign classes. This particular Ledermann-equality graph is therefore not generically sign-identifiable. We do not claim a classification of every graph at equality or identifiability of complete latent distributions.

\begin{corollary}[Exceptional regular cap]
For every complex off-diagonal datum there are at most twelve regular rank-six affine completions, including when a singular part of the same fibre is positive-dimensional.
\end{corollary}
If there were thirteen distinct regular roots, the implicit function theorem would continue all thirteen in disjoint neighborhoods. Their common observation neighborhood meets the nonempty Zariski-open twelve-root set, a contradiction. This argument does not bound singular exceptional roots or all isolated real feasible solutions.

\section{Reproducibility and formal scope}
The accompanying exact data and independent verifier implement the rational Schur, regularity and modular rank calculations. For the modular rank checks, the verifier uses a different prime and direct coefficient expansion rather than the structured finite inverse certificate used in the Lean proof. A finite arithmetic certificate is not a generic inference from sampled numerical solutions.

The formal companion (private release candidate; registration pending) contains the following named mathematical declarations. A clean 5,968-job build and protected default-kernel Comparator run passed on the repaired standalone source, with all five advertised endpoints accepted.
\begin{center}
\footnotesize
\begin{tabular}{p{.34\linewidth}p{.60\linewidth}}
\toprule
Claim&Lean endpoint (namespace abbreviated only in typography)\\
\midrule
Literal projective exhaustion and 1012 rank&\texttt{AtlasK4FixedPencil.}\newline\texttt{actual\_complex\_classification};\newline\texttt{AtlasK4SeedCalibration.}\newline\texttt{physical\_regular}, \texttt{count12}\\
Generic complex twelve, rank six&\texttt{AtlasK4SeedCalibration.}\newline\texttt{generic\_complex\_twelve\_rank\_six}\\
Actual open PSD/covariance chamber&\texttt{AtlasK4RealChamber.}\newline\texttt{open\_covariance\_exactly\_twelve}\\
Twelve physical classes, orthogonal equivalence&\texttt{AtlasCovarianceLoadings.}\newline\texttt{covariance\_twelve\_loading\_classes}\\
768 actual anchored full-support loadings&\texttt{AtlasAnchoredCovarianceFullSupport.}\newline\texttt{covariance\_exact\_768\_full\_support}\\
All-data cap for regular rank-six points&\texttt{AtlasK4SeedCalibration.}\newline\texttt{regular\_rank\_six\_fiber\_bound}\\
\bottomrule
\end{tabular}
\end{center}
The specific scoped chamber theorem has named kernel-checked endpoints, with standard axioms on those checks. The prose corollary about generic sign-identifiability is a written consequence of the covariance statement. The paper does not claim an all-dimensional theorem, a universal exceptional-fibre cap, or a formal count of scheme-theoretic multiplicities. The prepared Comparator challenge targets five statements: fixed affine count, fixed complex rank and normal regularity, generic complex count, twelve physical loading classes, and 768 full-support anchored loadings. The projective exhaustion and exceptional regular-fibre cap are separate kernel-checked results, not Comparator targets. The immutable tested archive and Challenge digest are recorded below; this proof comparison is not a Palomar registration or a claim of human verification. AI systems assisted in proof discovery, computational checking, formalization, and manuscript writing.

\begin{samepage}\noindent\textbf{Exact formal-source identity.} The private tested source revision and original protected archive are:
\begin{quote}\small\ttfamily
Commit: 7968c45e7235eabc4f555d795c4dd38f8894579d\\
atlas-twelve-lean-source-comparator-fix.zip\\
Archive SHA-256:\\
b38525ab7cad0f8a65d7268fe740264b08bc318ef78774e5a69f2d0e52bf0513\\
Challenge SHA-256:\\
5e8cf39b42c7dc42c42311372c6ccb8735bc56f988f7652dad55af987914acb1\\
Manifest SHA-256:\\
15aed3d94e130c42550a3019ab4f089e38be2016f469c826467115f45e84f643
\end{quote}
The comparison used Lean 4.36.0 with the pinned Mathlib revision and sandbox intact. The five statements are unchanged by the helper-proof repair. The independent-kernel and registry receipts are separate.\end{samepage}


\begin{thebibliography}{9}
\bibitem{ledermann} W. Ledermann. On the rank of the reduced correlational matrix in multiple-factor analysis. \emph{Psychometrika} 2 (1937), 85--93.
\bibitem{wilson} E. B. Wilson and J. Worcester. The resolution of six tests into three general factors. \emph{Proceedings of the National Academy of Sciences} 25 (1939), 73--77. \href{https://doi.org/10.1073/pnas.25.2.73}{doi:10.1073/pnas.25.2.73}.
\bibitem{shapiro} A. Shapiro. Identifiability of factor analysis: some results and open problems. \emph{Linear Algebra and Its Applications} 70 (1985), 1--7. \href{https://doi.org/10.1016/0024-3795(85)90038-2}{doi:10.1016/0024-3795(85)90038-2}.
\bibitem{bekker} P. A. Bekker and J. M. F. ten Berge. Generic global identification in factor analysis. \emph{Linear Algebra and Its Applications} 264 (1997), 255--263. \href{https://doi.org/10.1016/S0024-3795(96)00363-1}{doi:10.1016/S0024-3795(96)00363-1}.
\bibitem{sturma} N. Sturma, M. Kranzlmueller, I. Portakal and M. Drton. Matching criterion for identifiability in sparse factor analysis. \emph{Psychometrika} 91 (2026), 536--555. \href{https://doi.org/10.1017/psy.2026.10079}{doi:10.1017/psy.2026.10079}.
\bibitem{dss} M. Drton, B. Sturmfels and S. Sullivant. Algebraic factor analysis: tetrads, pentads and beyond. \emph{Probability Theory and Related Fields} 138 (2007), 463--493. \href{https://doi.org/10.1007/s00440-006-0033-2}{doi:10.1007/s00440-006-0033-2}.
\bibitem{drtonxiao} M. Drton and H. Xiao. Finiteness of small factor analysis models. \emph{Annals of the Institute of Statistical Mathematics} 62 (2010), 775--783. \href{https://doi.org/10.1007/s10463-010-0293-6}{doi:10.1007/s10463-010-0293-6}.
\bibitem{bbl} D. Bernstein, G. Blekherman and K. Lee. Typical ranks in symmetric matrix completion. \emph{Journal of Pure and Applied Algebra} 225 (2021), 106603. \href{https://doi.org/10.1016/j.jpaa.2020.106603}{doi:10.1016/j.jpaa.2020.106603}.
\end{thebibliography}
\end{document}